\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,mathrsfs,microtype}
\usepackage[margin=1.13in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdfauthor={Yan-cheng Lin},pdfdisplaydoctitle=true,pdftitle={Synchrony and Antisynchrony on a Path}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\title[Synchrony and Antisynchrony on a Path]{Synchrony and Antisynchrony on a Path}
\author{Yan-cheng Lin}
\address{Anhui University of Chinese Medicine, China (present affiliation)}
\email{lin522026298@outlook.com}
\urladdr{https://orcid.org/0009-0000-8474-1268}
\date{December 13, 2026}
\begin{document}
\begin{abstract}
Neuberger, Sieben and Swift proposed a list of all synchrony and
antisynchrony spaces of a path with odd internal dynamics and linear
difference coupling. We prove their Conjecture 6.4. A pattern of signed
coordinate identifications satisfies a second-order recurrence along
the path. Symmetry of the Laplacian leaves just four possibilities at
the first repetition or zero. Each determines a block whose length
divides the number of vertices. We also describe the spaces in the
cosine eigenbasis and give their number.
\end{abstract}
\maketitle

\section{The four blocks}

Consider a chain of six cells. Three possible patterns for their states are
\[
 (a,b,c,c,b,a),\qquad (a,b,a,a,b,a),\qquad (a,0,-a,-a,0,a).
\]
In each pattern the letters can vary independently. Why does the middle
zero in the last pattern persist? Its neighbours have opposite states,
so their contributions to the coupling cancel. This cancellation makes
it useful to study signed patterns directly.

Write $P_N$ for the path with vertices $0,\ldots,N-1$, where $N\geq 1$.
Let $V$ be a nonzero finite-dimensional real vector space. We seek all
linear subspaces of $V^N$ invariant under every vector field of the form
\begin{equation}\label{eq:chain}
 f_i(x)=g(x_i)+\sum_{j\sim i}h(x_j-x_i),
\end{equation}
where $g\colon V\to V$ is smooth and odd, and $h\colon V\to V$ is
linear. For a subspace $U$, invariance means $f(U)\subseteq U$.
Neuberger, Sieben and Swift~\cite[Definition~2.2]{NSS} denote this
family by $\mathcal D_{P_N,\ell}$. They gave the following construction
in Example~6.3 and conjectured its completeness.

For a block $S$ of length $q$ dividing $N$, form a word of length $N$
by writing $S$, its reversal, $S$, its reversal, and so on. All blocks
use the same variables. The word describes the subspace obtained by
letting those variables range independently over $V$.

\begin{theorem}\label{th:classification}
The common invariant subspaces of \eqref{eq:chain} are precisely the
spaces obtained by this construction from the blocks in the table.
\[
\begin{array}{lll}
 G_s     &(x_1,\ldots,x_s) &s\geq1,\\
 E_{2s-1}&(x_1,\ldots,x_{s-1},x_s,x_{s-1},\ldots,x_1)&s\geq2,\\
 O_{2s}  &(x_1,\ldots,x_s,-x_s,\ldots,-x_1)&s\geq1,\\
 O_{2s+1}&(x_1,\ldots,x_s,0,-x_s,\ldots,-x_1)&s\geq0 .
\end{array}
\]
The subscript is the length $q$. In particular $O_1=(0)$.
Each subspace occurs once.
\end{theorem}

The unsigned part of the list is also implicit in the classification of
balanced colourings of the integer line by Antoneli, Dias, Golubitsky
and Wang~\cite[Theorem~2.5]{ADGW}. Reflect an unsigned pattern across
each end of the path, placing the reflection axis halfway between
consecutive sites. Equality of Laplacian rows at sites of the same colour
then means that their two neighbour colours agree as multisets. The
two types in that classification admitting an edge reflection give $G$
and $E$. For signed patterns, equality of neighbour sums can also come
from cancellation. Nijholt, Sieben and Swift~\cite[Theorem~6.17]{NiSS}
showed that for connected graphs each nonzero variable in an invariant
antisynchrony pattern occurs equally often with either sign. On the path
we determine the positions of all these occurrences.

\section{Following a pattern from an endpoint}

A \emph{signed polydiagonal} is specified by a word in the symbols
$0,\pm x_1,\ldots,\pm x_s$. Each $x_j$ ranges freely over $V$.
After dropping unused variables, encode the pattern by an $N\times s$
real matrix $Z$ with rows
$z_i\in\{0,\pm e_1,\ldots,\pm e_s\}$, where $e_j$ denotes the $j$th
coordinate row. Write $L$ for the Laplacian of $P_N$, with the degree
on the diagonal and $-1$ at adjacent vertices.

\begin{lemma}\label{lem:linear}
A common invariant subspace is a signed polydiagonal. A signed
polydiagonal is invariant if and only if $L$ preserves the real column
space of $Z$.
\end{lemma}

\begin{proof}
This is the reduction in \cite[Theorem~5.2(1), Remarks 3.14 and
4.22]{NSS}. Here is a direct argument. For a common invariant subspace
$U$, record the coordinate identities $x_i=0$ and $x_i=\pm x_j$
holding identically on $U$. Choose $x\in U$ satisfying no additional
identities of these forms. This is possible since a finite union of
proper linear subspaces cannot cover a real vector space.

Choose one representative from each pair of nonzero values up to sign
among the coordinates of $x$. We may prescribe $g$ arbitrarily on
these representatives. Indeed, interpolate at the representatives
and their negatives with opposite values, then take the odd part of
the interpolant. Polynomial interpolation on this finite set follows
by first choosing a linear functional separating its points. With $h=0$
the vectors $f(x)$ thus exhaust the signed polydiagonal defined by the
recorded identities. They all belong to $U$, which proves equality.

Odd maps preserve the signed identities. The coupling in
\eqref{eq:chain} acts by $-L$ on the cell index and by $h$ on the
value space. Taking $h$ to be the identity proves necessity of the
column-space condition, and applying the two operators successively
proves sufficiency.
\end{proof}

Suppose now that $s>0$. By the lemma there is a real matrix $B$ with
$(2I-L)Z=ZB$. The endpoint degrees are accounted for by setting
$z_{-1}=z_0$ and $z_N=z_{N-1}$. We obtain
\begin{equation}\label{eq:walk}
 z_{i+1}=z_iB-z_{i-1}\qquad(0\leq i<N).
\end{equation}
The extra endpoint rows make this formula valid also for $N=1$.
The matrix $W=Z^{\mathsf T}Z$ is diagonal, with positive diagonal
entries counting occurrences up to sign. Symmetry of $2I-L$ implies
\begin{equation}\label{eq:sym}
 WB=B^{\mathsf T}W .
\end{equation}
In particular, $B_{ij}=0$ if and only if $B_{ji}=0$.

\begin{lemma}\label{lem:turn}
After renaming variables and choosing their signs, the word starts with
$e_1,\ldots,e_s$. The next row, possibly the extra right endpoint row,
is $e_s$, $-e_s$, $0$, or, for $s\geq2$, $e_{s-1}$.
\end{lemma}

\begin{proof}
A zero first row forces every row to vanish by \eqref{eq:walk}.
Write the longest initial sequence of distinct variables up to sign,
with no zero, as $e_1,\ldots,e_t$. The next row $f$ lies in their span,
even when $t=N$. Equation~\eqref{eq:walk} shows that each $e_jB$ for
$j\leq t$ lies in this span. Thus all subsequent rows stay in the span,
and $t=s$.

For $s=1$ we have $e_1 B=e_1+f$ and the list is immediate.
For $s\geq2$,
\[
 e_1 B=e_1+e_2,\qquad
 e_j B=e_{j-1}+e_{j+1}\quad(1<j<s),\qquad
 e_s B=e_{s-1}+f .
\]
If $f=\pm e_j$ for $j\leq s-2$, then $B_{sj}\ne0$ and $B_{js}=0$.
If $f=-e_{s-1}$, then $B_{s,s-1}=0$ and $B_{s-1,s}=1$.
Both contradict \eqref{eq:sym}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:classification}]
The zero space is given by $O_1$. Otherwise continue
\eqref{eq:walk} indefinitely, temporarily ignoring the right endpoint.
The two initial rows determine this extension uniquely. The recurrence
is unchanged under reversal and under simultaneous negation of all rows.

For $f=e_s$ the two adjacent copies of $e_s$ give a reflection across
the gap between them. For $f=e_{s-1}$ the two neighbours of $e_s$ are
equal, giving a reflection about the site $e_s$. For $f=-e_s$ there
is a reflection with sign change across the gap. For $f=0$ the next
row is $-e_s$, giving a reflection with sign change about the zero site.
In each case the indicated reflection is forced by uniqueness, since
the reflected sequence agrees with the original at two consecutive
sites. Reflecting back as far as the initial pair $z_{-1}=z_0$ gives,
respectively, the four blocks of the theorem followed by a repeat of
their last row. A repeated row forces another ordinary reflection.
Consequently the entire extension alternates the block and its reversal.

For $q>1$ there are no equal consecutive rows inside the block. Thus
the right endpoint condition holds exactly when $q$ divides $N$.
For $q=1$ it always holds. Conversely, for each proposed block choose
$B$ by the formulas in Lemma~\ref{lem:turn} with the corresponding $f$.
The same reflections construct exactly the proposed pattern and give
both endpoint conditions. Lemma~\ref{lem:linear} proves invariance.
Finally, the signed coordinate identities of the subspace recover the
first appearances and the first turn, so the normalized pattern is unique.
\end{proof}

\section{Counting and comparing the spaces}

Let $\tau(N)$ denote the number of positive divisors of $N$, and let
$N_{\rm odd}$ denote its odd part. Each divisor gives a $G$ and an $O$
block. Each odd divisor greater than one also gives an $E$ block.
The number of spaces is therefore
\[
 2\tau(N)+\tau(N_{\rm odd})-1 .
\]
For example, $P_6$ has nine spaces, as in \cite[Figure~14]{NSS}.

There is also a simple way to compare any two spaces without expanding
the blocks. For $V=\mathbb R$ put
\[
 v_k(i)=\cos\!\left(\frac{\pi k(i+1/2)}{N}\right),\qquad 0\leq k<N .
\]
\begin{proposition}
For $q\mid N$ put $d=N/q$. The scalar space for $G_q$ has basis
$\{v_{dj}:0\leq j<q\}$. For $E_q$ keep just the even $j$, and for $O_q$
keep just the odd $j$. Inclusion of spaces is equivalent to inclusion
of the corresponding index sets, also for general $V$.
\end{proposition}
\begin{proof}
The cosine addition formula, with the same repeated endpoints as in
\eqref{eq:walk}, gives $Lv_k=(2-2\cos(\pi k/N))v_k$. These eigenvalues
are distinct. For $k=dj$, reversing the first block multiplies it by
$(-1)^j$, as does translation by $q$. The successive blocks thus have
the required form. The parity restriction gives the reflection
symmetry or antisymmetry within a block, and the number of selected
modes equals the number of free variables in each case. This proves
the basis descriptions. Taking the same scalar spaces in each
coordinate of $V$ gives the inclusion criterion.
\end{proof}

For example, in $P_6$ the mode sets of $G_2$ and $E_3$ are
$\{0,3\}$ and $\{0,4\}$. Their intersection is the constant space.
Their vector sum has dimension three, yet the smallest common
invariant space containing them is $G_6$. Indeed, among the nine
patterns only $G_6$ contains all three modes $0,3,4$. Thus even
for a path, addition of subspaces can leave the list.

\par\medskip\begingroup\hyphenpenalty=10000\noindent\textbf{AI assistance.} GPT-series agents (OpenAI Codex) provided assistance. The author is responsible for the manuscript and accompanying code.\par\endgroup

\end{document}